\documentclass[a4paper,12pt]{article}
\usepackage[textwidth=164mm,textheight=230mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,longtable}
\usepackage[colorlinks=true,citecolor=blue,linkcolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title{Corrections and improved lower bounds for the\\ inducibility of $6$-vertex graphs}
\author{Bo Zhang\\[0.4em]
  \small Shenzhen MSU-BIT University, Shenzhen, China\\
  \small \href{mailto:zhangbo@smbu.edu.cn}{\texttt{zhangbo@smbu.edu.cn}}}
\date{}
\begin{document}

\maketitle

\begin{abstract}
Bodn\'ar, Gao, Le\'on, Liu, Pikhurko and Sun recently determined the inducibility of half of the $6$-vertex graphs ($39$ of the $78$ complement classes), and stated conjectured values together with numerical bounds for the remaining ones. We show that four of their twelve conjectured values (Conjectures~4.5, 4.7, 4.8 and~4.10) are strictly smaller than the corresponding inducibilities. In three cases, the stated part proportions are not stationary within their own construction family. In the fourth ($F_{29}$, a $5$-cycle plus an isolated vertex), the stated recursive construction has larger density than claimed, because a class of induced copies lying inside recursive parts was not counted. For each of the four graphs, we determine the unique optimum over the corresponding construction family. We then improve the lower bounds for $23$ of the $27$ graphs whose inducibility is open in that paper. The improvements come from a complete count in recursive constructions, from combining previously published constructions for disconnected graphs, from blow-ups of classical vertex-transitive graphs, and from new constructions found by computer search. For six graphs, the new lower bounds are within $4\cdot10^{-8}$ of the published numerical flag-algebra upper bounds, and we conjecture that the values of the corresponding constructions are the exact inducibilities. Every new lower bound is the exact density of an explicit construction, and was checked by independent implementations.

\end{abstract}

\section{Introduction}
For a graph $F$ on $k$ vertices, the \emph{inducibility} $\lambda_F$ is the limit, as $n\to\infty$, of the maximum fraction of $k$-vertex subsets of an $n$-vertex graph that induce a copy of~$F$. The notion was introduced by Pippenger and Golumbic~\cite{PG75}. They observed that the iterated balanced blow-up of $F$ gives $\lambda_F\ge k!/(k^k-k)$ for $k\ge2$, and conjectured that this is optimal for the cycle $C_k$, $k\ge5$. Equivalently, $\lambda_F=\sup_W p(F,W)$ over graphons~$W$, where $p(F,W)$ is the probability that $k$ independent samples from $W$ induce a copy of~$F$.

Razborov's flag algebras~\cite{Raz07} turned upper bounds for such problems into semidefinite programs, and most exact results since then use them. For example, Balogh, Hu, Lidick\'y and Pfender~\cite{BHLP16} proved the Pippenger--Golumbic conjecture for $C_5$. Even-Zohar and Linial~\cite{EZL15} surveyed the graphs on four vertices, whose inducibilities are all known except that of the path $P_4$. They also listed lower bounds and numerical upper bounds for all $34$ graphs on five vertices, and several of those have since been settled, for example in~\cite{BP26,LMR23,PST19}. Bodn\'ar, Gao, Le\'on, Liu, Pikhurko and Sun~\cite{BGLLPS} carried out the corresponding programme for graphs on six vertices. They determined $\lambda_F$ for half of them ($39$ of the $78$ complement classes; their Table~1). For the remaining graphs they gave conjectured values (their Conjectures~4.1--4.12, Table~2) and numerical lower and upper bounds (Table~3). Throughout, we use their labels $F_i$ and their notation $W(P,E)$ for step graphons with recursive parts.

\paragraph{Versions and related work.}
The conjecture numbers and tabulated baselines discussed below refer to version~3 of Bodn\'ar et al.~\cite{BGLLPS}; see also their version~4~\cite{BGLLPSv4}. Kyzlasov~\cite{Kyzlasov2026} independently found counterexamples to the same four conjectured values as stated in version~3 and also reports the same Petersen lower bound for $F_{26}$ and $F_{47}$. The improvements below are comparisons with version~3, not claims to improve on subsequent results.

\subsection*{Our results}
\begin{enumerate}
\item \textbf{Four conjectures are false as stated} (Section~\ref{sec:conj}): Conjectures 4.5 ($F_{22}$), 4.7 ($F_{29}$), 4.8 ($F_{34}$) and 4.10 ($F_{62}$). In each case we determine the unique maximiser over the stated construction family (Theorem~\ref{thm:conj}).
\item \textbf{A counting gap for recursive constructions} (Section~\ref{sec:gap}): when $F$ has an isolated vertex and the construction has a recursive part that is not adjacent to the rest, the formula used in~\cite{BGLLPS} for recursive constructions does not count the copies with the non-trivial component inside the recursive part. For $F_{29}$ this changes the conjectured value. For $F_{39}$ and $F_{41}$, the printed lower bounds coincide with the maximum of the same truncated formula over the drawn templates, and the complete count is strictly larger.
\item \textbf{Improved lower bounds for 23 of the 27 open graphs} (Section~\ref{sec:lower}, Table~\ref{tab:main}). The only graphs of Table~3 of~\cite{BGLLPS} that we do not improve are $F_5$, $F_{25}$, $F_{60}$ and $F_{73}$. We separate the improvements that follow directly from published constructions, those that come from blow-ups of classical graphs, and those that come from constructions found by our search.
\item \textbf{Six candidate exact values} (Section~\ref{sec:exact}): for $F_{41}$, $F_{42}$, $F_{74}$, $F_{39}$, $F_{47}$ and $F_{26}$, the new lower bound is within $4\cdot 10^{-8}$ of the numerical upper bound of~\cite{BGLLPS}. Two of the candidate values are quadratic irrationals, one is a cubic irrational, and three are rational: $\lambda_{F_{74}}\overset{?}{=}360/7381$ and $\lambda_{F_{26}}\overset{?}{=}\lambda_{F_{47}}\overset{?}{=}480/11111$.
\end{enumerate}
All new lower bounds are exact densities of explicit constructions. They were checked by independent exact implementations, and the separate supplementary archive contains the witnesses together with a stand-alone verifier (Section~\ref{sec:verify}).

\section{Preliminaries}
We use the notation of~\cite[Section~4]{BGLLPS}. A \emph{template} $W(P,E)$ has parts $V_0,\dots,V_{m-1}$ with measures $P=(p_0,\dots,p_{m-1})$, $p_i>0$, $\sum_i p_i=1$. For $i\ne j$, the value $E(i,j)\in[0,1]$ is the constant edge density between $V_i$ and $V_j$. A diagonal value $E(i,i)\in[0,1]$ is the constant density inside $V_i$, and $E(i,i)=R$ means that $V_i$ contains a copy of the whole graphon $W(P,E)$, scaled to measure $p_i$. A part with constant density $\alpha\in(0,1)$ is a quasirandom block: pairs of sampled vertices are adjacent independently with probability~$\alpha$. For a graph $F$ on $k$ vertices, $p(F,W)$ denotes the probability that $k$ independent samples from $W$ induce a copy of $F$. We have $p(F,W)=\frac{k!}{|\mathrm{Aut}(F)|}\,t(F,W)$, where $t(F,W)$ is the probability that the samples induce $F$ with a fixed labelling. Since $p(F,W)=p(\overline F,\overline W)$, we have $\lambda_F=\lambda_{\overline F}$.

The \emph{plain} balanced blow-up of a graph $G$ on $m$ vertices is the template with $m$ parts of measure $1/m$, $E(i,j)=1$ for $ij\in E(G)$ and $0$ otherwise, and empty diagonal blocks. The \emph{iterated} balanced blow-up is the same template with $E(i,i)=R$ for all~$i$.

\begin{lemma}[Module lemma]\label{lem:module}
Let $W=W(P,E)$ be a template in which every off-diagonal value lies in $\{0,1\}$. Let $\phi$ assign the vertices of a labelled copy of $F$ to parts of $W$ with positive contribution. Then, for every $i$, the set $\phi^{-1}(i)$ is a module of $F$: every vertex of $F$ outside $\phi^{-1}(i)$ is adjacent to all vertices of $\phi^{-1}(i)$ or to none of them.
\end{lemma}
\begin{proof}
Let $v\notin\phi^{-1}(i)$, with $\phi(v)=j\ne i$. The adjacency between the sample of $v$ and any sample in $V_i$ is determined by $E(i,j)\in\{0,1\}$. Hence it is the same for all vertices of $\phi^{-1}(i)$.
\end{proof}

Consequently, if the only non-trivial proper modules of $F$ are known, the contributing assignments are easy to list. Every vertex set inside a recursive part again contributes the corresponding lower-order density of the whole graphon. Moving the term in which all $k$ vertices fall into the same recursive part to the left-hand side gives a linear equation for $p(F,W)$.

For example, let $F$ be a \emph{prime} graph on $k\ge2$ vertices (it has no non-trivial proper module), and let $W$ be the iterated balanced blow-up of a graph $G$ on $m\ge2$ vertices. If $G$ contains exactly $c$ induced copies of $F$, then Lemma~\ref{lem:module} leaves only the assignments to $k$ distinct parts and the assignment of all vertices to one part, so $p(F,W)=k!\,c/m^k+m\cdot m^{-k}p(F,W)$, that is,
\begin{equation}\label{eq:prime}
p(F,W)=\frac{k!\,c}{m^k-m}.
\end{equation}
For the plain balanced blow-up, the same argument gives $p(F,W)=k!\,c/m^k$.

\begin{lemma}[Splicing]\label{lem:splice}
Let $k\ge3$, let $F=H\sqcup K_1$ with $H$ connected on $k-1$ vertices, let $U$ be a graphon, and write $h=p(H,U)$ and $d=p(F,U)$. For $W=xU\sqcup(1-x)U$,
\[
p(F,W)=\bigl[x^{k}+(1-x)^{k}\bigr]d+k\bigl[x^{k-1}(1-x)+x(1-x)^{k-1}\bigr]h .
\]
In particular, for $k=6$ we have $\lambda_F\ge C\,\lambda_H$, where $C=\max_x 6[x^5(1-x)+x(1-x)^5]=(10\sqrt{10}-28)/9$.
\end{lemma}
\begin{proof}
Since $H$ is connected and the two copies are not joined, an induced copy of $F$ either lies inside one copy, or has $H$ in one copy and the isolated vertex in the other. Any of the $k$ sampled vertices can play the role of the isolated vertex, and since $H$ has $k-1\ge2$ vertices, these events are disjoint.
\end{proof}

The same argument applies to any graph with two components, and to two different graphons. This type of construction was used by Even-Zohar and Linial~\cite{EZL15} for disconnected graphs, and we claim no novelty for the method.

\begin{lemma}[Two-component splicing]\label{lem:splice2}
Let $F=H_1\sqcup H_2$, where $H_1$ and $H_2$ are connected graphs on $a$ and $b$ vertices, $a+b=k$. Let $U_1,U_2$ be graphons and $W=xU_1\sqcup(1-x)U_2$, where the two parts are not joined. If $H_1\not\cong H_2$, then
\begin{multline*}
p(F,W)=x^kp(F,U_1)+(1-x)^kp(F,U_2)\\
+\binom{k}{a}\Bigl[x^a(1-x)^b\,p(H_1,U_1)\,p(H_2,U_2)+x^b(1-x)^a\,p(H_2,U_1)\,p(H_1,U_2)\Bigr].
\end{multline*}
If $H_1\cong H_2$, the bracket is replaced by $x^a(1-x)^a\,p(H_1,U_1)\,p(H_1,U_2)$.
\end{lemma}
\begin{proof}
Each sample lies in the first part with probability $x$, independently, and, conditioned on this, the samples in each part are independent samples from $U_1$ or $U_2$. If the samples are split into non-empty sets $S_1,S_2$, the induced graph is the disjoint union of the graphs induced on $S_1$ and on $S_2$. This union is isomorphic to $F$ only if both graphs are connected and are $H_1$ and $H_2$ in some order. Summing over the $\binom ka$ choices of $S_1$ with $|S_1|=a$ and the $\binom kb$ choices with $|S_1|=b$ gives the bracket; when $a=b$ the two sums run over the same sets and each contributes once per order. If $H_1\cong H_2$, each split is counted once.
\end{proof}

Lemma~\ref{lem:splice} is the case $H_2=K_1$, $U_1=U_2$, $k\ge3$. For $k=2$ both components are single vertices, and Lemma~\ref{lem:splice2} with $H_1\cong H_2$ applies instead. We also use the case $U_1\ne U_2$ (for $F_{16}$ in Section~\ref{sec:lower}).

\section{Four conjectures of Bodn\'ar et al.}\label{sec:conj}

\begin{theorem}\label{thm:conj}
With the edge pattern $E$ of the respective conjecture in~\cite{BGLLPS} fixed and the proportions $P$ ranging over the open simplex, the following hold.
\begin{enumerate}
\item ($F_{22}$, Conjecture~4.5) The density is maximised uniquely at $(c,c,\tfrac12-c,\tfrac12-c)$, where $c$ is the unique root of $4c^6-6c+1$ in $(0,\tfrac12)$. The maximum is $0.0617310419636\ldots>1440/23327$.
\item ($F_{34}$, $F_{62}$, Conjectures~4.8 and~4.10) For both graphs, the density is maximised uniquely when each recursive part has measure $c$ and each other part has measure $\tfrac13-c$, where $c$ is the unique root of $6c^6-9c+1$ in $(0,\tfrac13)$. The maximum is $0.0650311042992\ldots>5760/88573$.
\item ($F_{29}$, Conjecture~4.7) The stated construction (all six proportions equal to $\tfrac16$) has density exactly $6232/402745>24/1555$. The density is maximised uniquely at the point where the five cycle parts have measure $c$ and the remaining part has measure $1-5c$, where $c\approx 0.166695538$ is the unique root in $(0,\tfrac15)$ of the polynomial $q_{13}$ in~\eqref{eq:q13}. The maximum is $0.0154738178556\ldots$.
\end{enumerate}
In particular, the values conjectured in Conjectures~4.5, 4.7, 4.8 and~4.10 of~\cite{BGLLPS} are strictly smaller than the corresponding inducibilities.
\end{theorem}

The last sentence needs only exhibited points: for (1), the derivative along the symmetric line at $c=\frac16$ is $51840/544148929>0$. For (2), the logarithmic derivative at $c=\frac19$ is $27/88573>0$. For (3), the stated construction itself exceeds the claimed value. The uniqueness statements are new results about the construction families. They do not determine any inducibility. In fact, for $F_{29}$ the construction family of Conjecture~4.7 is not optimal: Lemma~\ref{lem:splice} gives a larger value (Section~\ref{sec:splice}).

\begin{remark}\label{rem:f62}
The drawing of the construction for $F_{62}$ in Table~2 of~\cite{BGLLPS} does not agree with the text of Conjecture~4.10. With the proportions of the conjecture, the template read off the drawing has density only $14400/1151449\approx0.0125$. We use the text of the conjecture throughout.
\end{remark}

\subsection{Proof for \texorpdfstring{$F_{22}$}{F22}}
In the template of Conjecture~4.5, $E(0,1)=E(0,2)=E(1,3)=1$, parts $0$ and $1$ are recursive, and parts $2$ and $3$ are empty. The graph $F_{22}$ has edges $01,03,04,12,15$. Its two centres are $0$ and $1$, and its only non-trivial proper modules are the leaf pairs $\{3,4\}$ and $\{2,5\}$. By Lemma~\ref{lem:module}, a copy that does not lie inside one part uses the pattern $(1,1,2,2)$: the centres go to parts $0$ and $1$, and the leaf pairs go to parts $3$ and $2$, respectively. Hence
\[
d(x)=\frac{180\,x_0x_1x_2^2x_3^2}{1-x_0^6-x_1^6}.
\]
\emph{Step 1.} For fixed $x_0,x_1$, the identity $x_2x_3=\frac14[(x_2+x_3)^2-(x_2-x_3)^2]$ shows that the numerator is maximised uniquely at $x_2=x_3$.

\emph{Step 2.} Write $s=x_0+x_1$ and $u=x_0x_1\in(0,s^2/4]$. Then $1-x_0^6-x_1^6=D(s,u):=1-s^6+6s^4u-9s^2u^2+2u^3$, and
\[
\frac{\partial}{\partial u}\,\frac{u}{D(s,u)}=\frac{1-s^6+u^2(9s^2-4u)}{D(s,u)^2}>0 .
\]
Hence $x_0=x_1$ at any maximum.

\emph{Step 3.} With $x=(c,c,\frac12-c,\frac12-c)$ we have $f(c)=180c^2(\frac12-c)^4/(1-2c^6)$ and
\[
f'(c)=\frac{45c(1-2c)^3}{2(1-2c^6)^2}\,\bigl(4c^6-6c+1\bigr).
\]
The polynomial $h(c)=4c^6-6c+1$ satisfies $h(0)=1$, $h(\frac12)=-\frac{31}{16}$ and $h'(c)\le-\frac{21}{4}$ on $[0,\frac12]$. So $h$ has a unique root $c_*$, and $f$ increases strictly before $c_*$ and decreases strictly after it. Steps 1--3 are strict away from the optimal point. \qed

\subsection{Proof for \texorpdfstring{$F_{34}$ and $F_{62}$}{F34 and F62}}
Both templates have three recursive parts and three non-recursive parts. Each graph has exactly one non-trivial proper module ($\{3,4\}$ for $F_{34}$ and $\{4,5\}$ for $F_{62}$). An enumeration of all $6^6$ top-level assignments, which is short to check by hand using Lemma~\ref{lem:module}, gives six contributing non-monochromatic assignments (assignments that do not map all six vertices into one part) for each graph. In each of them every recursive part receives at most one vertex, so no lower-order recursive density appears. Both graphs have automorphism groups of order~$2$. After relabelling the recursive parts as $a_0,a_1,a_2$ and the others as $b_0,b_1,b_2$, both densities become
\[
D(a,b)=\frac{360\,b_0b_1b_2\sum_{i<j}a_ia_j(b_i+b_j)}{1-\sum_ia_i^6}.
\]
Write $s=\sum a_i$, $a_i=su_i$ and $b_i=(1-s)v_i$, with $u_i,v_i>0$ and $\sum u_i=\sum v_i=1$. Since $\sum_{i<j}a_ia_j(b_i+b_j)=\sum_ib_ia_i(s-a_i)$, we get $D=360s^2(1-s)^4K/(1-s^6f)$, where
\[
p=v_0v_1v_2,\quad q=\sum_{i<j}v_iv_j,\quad Q=\sum_iv_iu_i(1-u_i),\quad K=pQ,\quad f=\sum_iu_i^6 .
\]
Put $A=\sum_i(u_i-\frac13)^2$ and $K_0=\frac{2}{243}$. The proof rests on two inequalities, valid for all $u,v$:
\begin{equation}\label{eq:twoineq}
K\le K_0-\frac{A}{432},\qquad f\le\frac{1}{243}+3A .
\end{equation}

\begin{proof}[Proof of the first inequality in~\eqref{eq:twoineq}]
Let $\lambda=p/q=1/\sum_i v_i^{-1}$ and $u_i^*=(1-\lambda/v_i)/2$. Then $\sum_iu_i^*=1$, and completing the square gives
\[
Q=\frac{1-\lambda}{4}-\sum_iv_i(u_i-u_i^*)^2\le\frac{1-p/q}{4}.
\]
Since $q\le\frac13$, $p\le\frac1{27}$, and $p-3p^2$ is increasing on $[0,\frac1{27}]$,
\begin{equation}\label{eq:K0}
K\le\frac{p-p^2/q}{4}\le\frac{p-3p^2}{4}\le\frac{2}{243}=K_0,
\end{equation}
with equality only if all $u_i$ and $v_i$ equal $\frac13$. Write $\alpha_i=u_i-\frac13$, $\beta_i=v_i-\frac13$ and $B=\sum_i\beta_i^2$, so that $A=\sum_i\alpha_i^2$.

\emph{Case 1: $\min_iv_i\ge\frac16$.} Expanding gives $Q=\frac29-\sum_iv_i\alpha_i^2+\frac13\sum_i\alpha_i\beta_i$. The identity
\[
\frac{A}{24}+\frac{2B}{3}-\frac13\sum_i\alpha_i\beta_i=\frac1{24}\sum_i(\alpha_i-4\beta_i)^2\ge0,
\]
together with $v_i\ge\frac16$, gives $Q\le\frac29-\frac A8+\frac{2B}3$. Next, $\frac1{54}\le p\le\frac1{27}-\frac B9$. For the lower bound, write $v_i=\frac16+z_i$ with $z_i\ge0$ and $\sum z_i=\frac12$; then $p=\frac1{54}+\frac16\sum_{i<j}z_iz_j+z_0z_1z_2$. For the upper bound, $p=\frac1{27}-\frac B6+\beta_0\beta_1\beta_2$, so it suffices to show $\beta_0\beta_1\beta_2\le B/18$. This is clear if the product is non-positive. Otherwise, since $\sum_i\beta_i=0$, the $\beta_i$ are $(r+w,-r,-w)$ in some order, with $0<r,w\le\frac16$, and
\[
B-18\beta_0\beta_1\beta_2=2(r-w)^2+6rw\bigl(1-3(r+w)\bigr)\ge0 .
\]
Hence
\[
K\le p\Bigl(\frac29+\frac{2B}3\Bigr)-\frac{pA}8\le\Bigl(\frac1{27}-\frac B9\Bigr)\Bigl(\frac29+\frac{2B}3\Bigr)-\frac A{432}=\frac2{243}-\frac{2B^2}{27}-\frac A{432}\le K_0-\frac A{432}.
\]

\emph{Case 2: $m=\min_iv_i<\frac16$.} By the AM--GM inequality applied to the other two $v_i$, $p\le m(1-m)^2/4\le\frac{25}{864}$, because $m(1-m)^2$ has derivative $(1-m)(1-3m)>0$ on $[0,\frac16]$. By the first two steps of~\eqref{eq:K0} and the monotonicity of $p-3p^2$,
\[
K\le\frac14\cdot\frac{25}{864}\Bigl(1-\frac{75}{864}\Bigr)=\frac{19725}{2985984}.
\]
Since $A=\sum_iu_i^2-\frac13\le\frac23$ and $K_0-\frac{2/3}{432}-\frac{19725}{2985984}=\frac1{12288}>0$, the inequality holds strictly in this case.
\end{proof}

\begin{proof}[Proof of the second inequality in~\eqref{eq:twoineq}]
For $0\le X\le1$,
\[
X^6-\frac1{729}-\frac2{81}\Bigl(X-\frac13\Bigr)=\Bigl(X-\frac13\Bigr)^2\Bigl(X^4+\frac23X^3+\frac13X^2+\frac4{27}X+\frac5{81}\Bigr).
\]
The second factor has non-negative coefficients with sum $\frac{179}{81}<3$, so it is at most $3$. Put $X=u_i$ and sum over $i$; the linear term vanishes because $\sum_i(u_i-\frac13)=0$.
\end{proof}

\emph{Completion of the proof.} If $s\ge\frac12$, then $f\le1$ and $K\le K_0$ give $D\le H(s):=\frac{80}{27}\,s^2(1-s)^4/(1-s^6)$. Since
\begin{gather*}
\frac{H'(s)}{H(s)}=\frac{2(1-3s+2s^6)}{s(1-s)(1-s^6)},\\
1-3s+2s^6=(1-s)(1-2s-2s^2-2s^3-2s^4-2s^5),
\end{gather*}
$H$ is strictly decreasing on $[\frac12,1)$, and $D\le H(\frac12)=\frac{80}{1701}<\frac{5760}{88573}$. The last value is attained at $a_i=\frac19$, $b_i=\frac29$, so the maximum is not attained with $s\ge\frac12$. Now let $s<\frac12$, put $r=s^6<\frac1{64}$ and $D_0=1-r/243$. By~\eqref{eq:twoineq},
\begin{align*}
K_0(1-rf)-KD_0&\ge K_0(1-rf)-\Bigl(K_0-\frac A{432}\Bigr)D_0=\frac{AD_0}{432}-K_0r\Bigl(f-\frac1{243}\Bigr)\\
&\ge A\Bigl(\frac{D_0}{432}-3K_0r\Bigr).
\end{align*}
The last bracket decreases in $r$ and equals $\frac{12959}{6718464}>0$ at $r=\frac1{64}$. Hence $K/(1-s^6f)\le K_0/(1-s^6/243)$, strictly if $A>0$. If $A=0$, then $u_i=\frac13$, and by the equality case of~\eqref{eq:K0}, equality holds only for $v_i=\frac13$. So, for each fixed $s<\frac12$, the unique optimum is $a_i=s/3$, $b_i=(1-s)/3$. With $c=s/3$, the remaining function $g(c)=2160c^2(\frac13-c)^4/(1-3c^6)$ satisfies
\[
\frac{g'(c)}{g(c)}=\frac{\tfrac23\,(6c^6-9c+1)}{c(\frac13-c)(1-3c^6)} .
\]
The polynomial $6c^6-9c+1$ has derivative at most $36\cdot3^{-5}-9<0$ on $(0,\frac13)$, and it is positive at $c=\frac19$ and negative at $c=\frac16$. So it has a unique root $c_*\in(\frac19,\frac16)$, and $g$ increases strictly before $c_*$ and decreases strictly after it. \qed

\subsection{Proof for \texorpdfstring{$F_{29}$}{F29}}
The graph $F_{29}=C_5\sqcup K_1$ has exactly one non-trivial proper module, namely its $5$-cycle, and $C_5$ has none. In the template of Conjecture~4.7, the parts $0,1,2,5,3$ form a $5$-cycle, part $4$ is isolated, and all six parts are recursive. By Lemma~\ref{lem:module}, a copy of $C_5\sqcup K_1$ that does not lie inside one part either uses six distinct parts, or has its $5$-cycle inside one part and its isolated vertex in a different part that is not adjacent to it. There are $20$ ordered pairs of distinct non-adjacent parts. With $q=p(C_5,W)$ and $d=p(F_{29},W)$ this gives
\[
q=\frac{120+6q}{6^5},\qquad d=\frac{720+120q+6d}{6^6},
\]
so $q=4/259$ and $d=6232/402745$. The formula used in~\cite{BGLLPS} omits the middle term $120q$ and gives $24/1555$ (see Section~\ref{sec:gap}).

For general proportions, write $y_0,\dots,y_4$ for the cycle parts in cyclic order (indices modulo $5$) and $z$ for the isolated part. The same classification gives
\[
d(y,z)=\frac{720\,P\,N}{D_5D_6},\qquad N=z+z^5-2z^6+T,
\]
where $P=\prod_iy_i$, $T=\sum_iy_i^5(y_{i+2}+y_{i-2})$ and $D_r=1-z^r-\sum_iy_i^r$. All denominators are positive on the open simplex. The proof of uniqueness is computer-assisted, in the sense that the steps below reduce it to finitely many exact rational inequalities. It has four steps. Write $M=\max_iy_i$, $s=1-z$, $C_j(t)=1+t+\dots+t^{j-1}$, and note $z+z^5-2z^6=z(1-z)B(z)$ with $B(z)=C_4(z)+2z^4$. The thresholds below are compared with the value $6232/402745>\frac{77}{5000}>\frac3{200}$ of the stated construction.

\emph{(i) A large cycle part: $M\ge\frac3{10}$.} By the AM--GM inequality, $P\le M\bigl((s-M)/4\bigr)^4$. Also $\sum_iy_i^r\le M^{r-1}s$, so $D_5\ge s\,(C_5(z)-M^4)$ and $D_6\ge s\,(C_6(z)-M^5)$. Further, $T\le M^4\sum_iy_i(y_{i+2}+y_{i-2})=2M^4Q'$, where $Q'$ is the sum of $y_iy_j$ over the five edges $\{i,i+2\}$ of the complementary $5$-cycle. For two non-adjacent vertices of that cycle with positive weights, $Q'$ is affine in their weights when their sum is fixed; moving all of the weight to the one whose neighbours have larger total weight does not decrease $Q'$ and shrinks the support. Repeating this, the support becomes a clique, that is, at most two adjacent vertices, so $Q'\le s^2/4$ and $T\le M^4s^2/2$. (This argument bounds the quadratic form only; it says nothing about $d$.) Put $w=1-M$ and $u=z/w\in[0,1]$. Since $C_5(z)-M^4=w\,[C_4(M)+uC_4(z)]$ and $C_6(z)-M^5=w\,[C_5(M)+uC_5(z)]$, we obtain $d\le U(M,u)$, where
\[
U(M,u)=\frac{45}{16}\cdot\frac{M(1-M)^2(1-u)^4\bigl[zB(z)/(1-z)+M^4/2\bigr]}{[C_4(M)+uC_4(z)]\,[C_5(M)+uC_5(z)]},\qquad z=u(1-M).
\]
This upper bound is continuous on the closed rectangle $[\frac3{10},1]\times[0,1]$, where all denominators are positive. A binary subdivision of the rectangle into $36$ sub-rectangles (maximal depth $10$) proves $U<\frac3{200}$ on the whole rectangle. On a leaf $[m_l,m_h]\times[u_l,u_h]$, with $z_l=u_l(1-m_h)$ and $z_h=u_h(1-m_l)$, it uses the bounds
\begin{itemize}
\item $M(1-M)^2\le$ its maximum over $\{m_l,m_h\}\cup(\{\frac13\}\cap[m_l,m_h])$;
\item $(1-u)^4\le(1-u_l)^4$;
\item $zB(z)/(1-z)+M^4/2\le z_hB(z_h)/(1-z_h)+m_h^4/2$;
\item $C_4(M)+uC_4(z)\ge C_4(m_l)+u_lC_4(z_l)$ and $C_5(M)+uC_5(z)\ge C_5(m_l)+u_lC_5(z_l)$.
\end{itemize}
All $36$ leaf bounds are exact rationals and are strictly smaller than $\frac3{200}$. The largest is
\[
\frac{6006674119113791881871360000}{400823588568982013544534343311}.
\]
The subdivision tree is included in the supplementary material.

\emph{(ii) An extreme isolated part.} Suppose first that $M\le\frac3{10}$ and $z\le\frac1{20}$. Then $P\le(s/5)^5\le\frac1{3125}$, $T\le M^4s^2\le M^4$, $z+z^5-2z^6\le a+a^5$ with $a=\frac1{20}$, $D_5\ge1-a^5-M^4$ and $D_6\ge1-a^6-M^5$. All these bounds are monotone in $M$, so we may put $M=\frac3{10}$:
\[
d\le\frac{720}{3125}\cdot\frac{a+a^5+(3/10)^4}{[1-a^5-(3/10)^4][1-a^6-(3/10)^5]}=\frac{304612966400}{22516380006649}<\frac{77}{5000}.
\]
Suppose next that $z\ge\frac12$, so $s\le\frac12$; no bound on $M$ is needed. Then $\sum_iy_i^r\le s^r$, and $zs\le\frac14$ gives
\[
D_5\ge1-z^5-s^5=5zs(1-zs)\ge\tfrac{15}4zs,\qquad D_6\ge1-z^6-s^6=zs\bigl(6-9zs+2(zs)^2\bigr)\ge\tfrac{15}4zs.
\]
With $P\le s^5/3125$, $T\le s^6$ and $z+z^5-2z^6=zs(1+z+z^2+z^3+2z^4)\le6zs$, we obtain
\[
d\le\frac{256}{15625}\Bigl(\frac{6s^4}{z}+\frac{s^9}{z^2}\Bigr)\le\frac{256}{15625}\Bigl(\frac34+\frac1{128}\Bigr)=\frac{194}{15625}<\frac{77}{5000}.
\]

\emph{(iii) Strict log-concavity for fixed $z$.} By (i) and (ii), every point with $d\ge6232/402745$ satisfies $M<\frac3{10}$ and $\frac1{20}<z<\frac12$. Fix such a $z$ and consider the convex section $\{0<y_i\le m\}$ with $m=\frac3{10}$ and $\sum_iy_i=1-z$. For $L=\log d$, the Hessian in the $y$-variables is
\[
\nabla^2L=-\operatorname{diag}(y_i^{-2})+\frac{\nabla^2T}{N}-\frac{\nabla T\,\nabla T^{t}}{N^2}+\sum_{r=5,6}\Bigl[\frac{r(r-1)\operatorname{diag}(y_i^{r-2})}{D_r}+\frac{r^2\,(y_i^{r-1})_i(y_i^{r-1})_i^{t}}{D_r^2}\Bigr].
\]
On the section, $N\ge z\ge\frac1{20}$ (as $z^5-2z^6\ge0$ for $z\le\frac12$), $D_5\ge1-(\frac12)^5-m^4>\frac{24}{25}$ and $D_6\ge1-(\frac12)^6-m^5>\frac{49}{50}$. The diagonal entries of $\nabla^2T$ are $20y_i^3(y_{i+2}+y_{i-2})\le40m^4$, and each row has two non-zero off-diagonal entries $5(y_i^4+y_j^4)\le10m^4$, so its largest eigenvalue is at most $60m^4$. Dropping the negative semidefinite term and bounding the positive matrices by row sums gives $v^t\nabla^2L\,v\le(-m^{-2}+K)\|v\|^2$, where
\[
K=\frac{60m^4}{1/20}+\frac{20m^3}{24/25}+\frac{125m^8}{(24/25)^2}+\frac{30m^4}{49/50}+\frac{180m^{10}}{(49/50)^2}=\frac{1295751988521}{122931200000}<\frac{100}9-\frac12 .
\]
So the Hessian is at most $-\frac12I$ on the section, and $L$ is strictly concave there. The section and $L$ are invariant under the cyclic rotations of $(y_0,\dots,y_4)$. Averaging a point over the five rotations gives $y_i=(1-z)/5$, and by strict concavity this strictly increases $d$ unless all $y_i$ are already equal.

\emph{(iv) The symmetric line.} On the line $y_i=c$, $z=1-5c$, $0<c<\frac15$, write $h(c)=d(c,\dots,c,1-5c)$. With $A(c)=624c^4-625c^3+250c^2-50c+5$ and $B(c)=3126c^5-3750c^4+1875c^3-500c^2+75c-6$ we have $D_5=5cA(c)$, $D_6=-5cB(c)$ and $h'(c)=-720c^3q_{13}(c)/(A(c)^2B(c)^2)$, where
\begin{equation}\label{eq:q13}
\begin{aligned}
q_{13}(c)={}&2683362000c^{13}-8296408800c^{12}+12007782240c^{11}-10798681442c^{10}\\
&+6751215643c^9-3107635500c^8+1086690150c^7-293122120c^6\\
&+61171731c^5-9786250c^4+1170750c^3-99600c^2+5430c-144 .
\end{aligned}
\end{equation}
The Sturm sequence of $q_{13}$, computed with exact rational remainders, has $7$ sign changes at $0$ and $6$ at $\frac15$. So $q_{13}$ has exactly one root in $(0,\frac15)$. Since $q_{13}(0)<0<q_{13}(\frac15)$, $h$ increases strictly before this root and decreases strictly after it.

Steps (i) and (ii) confine every point with $d\ge6232/402745$ to the region of step (iii). Step (iii) reduces that region to the symmetric line, and step (iv) gives the unique maximiser on the line. Exact rational interval arithmetic gives
\begin{align*}
\max d&\ge0.01547381785569835908175795513507565,\\
\max d&\le0.01547381785569835908175795513507566.
\end{align*}
\qed

The steps above were checked by two separate exact programs. One program generates the certificate. The other reads only the certificate and recomputes every leaf bound, the polynomial $q_{13}$, its root count, and the Hessian margin, which it bounds from below by $\frac{631352103311}{1106380800000}>\frac12$. These checks are mechanical, but this is not a formally verified proof.

\section{A counting gap for recursive constructions}\label{sec:gap}
\begin{proposition}\label{prop:gap}
Let $F=H\sqcup K_1$ with $H$ connected on five vertices. Let $W$ consist of a non-recursive core together with a recursive part $V_z$ of measure $z\in(0,1)$ that has no edges to the core. Let $B$ be the probability that five samples land in the core and induce $H$, and suppose $F$ has no copy inside the core. Then $q=p(H,W)=B/(1-z^5)$ and
\[
p(F,W)=\frac{6zB+6z^5(1-z)q}{1-z^6}.
\]
The formula used in~\cite{BGLLPS} for recursive constructions omits the second term in the numerator.
\end{proposition}
\begin{proof}
Since $H$ is connected and there are no edges between $V_z$ and the core, a copy of $H$ lies entirely in the core or entirely in $V_z$. Hence $q=B+z^5q$. For $F$, consider where the six samples land. All six in the core contributes nothing, by assumption, and all six in $V_z$ contributes $z^6p(F,W)$. Since there are no edges between the two sides, the samples on each side induce a union of components of the induced graph, and a union of components of $F$ has $0$, $1$, $5$ or $6$ vertices. So, if the induced graph is $F$, one side receives at most one sample. If exactly one sample lies in $V_z$, the other five must induce $H$ in the core: this contributes $6zB$. If exactly one sample lies in the core, the five samples in $V_z$ must induce $H$ in the scaled copy of $W$: this contributes $6(1-z)z^5q$. Solving for $p(F,W)$ gives the formula. The computer notebook accompanying~\cite{BGLLPS} computes the density of a recursive construction as \texttt{cons\_top.density(targ)/(1-dens\_rec)}; this assigns weight zero to the copies in which the $5$-vertex component lies inside $V_z$ and the isolated vertex outside it, which is the term $6z^5(1-z)q$.
\end{proof}

The construction of Conjecture~4.7 for $F_{29}$ is not of the form in Proposition~\ref{prop:gap}, because all six of its parts are recursive. The same gap occurs there: the omitted term is the term $120q$ in Section~\ref{sec:conj}, and it changes the value from $24/1555$ to $6232/402745$.

For $F_{39}$ and $F_{41}$, \cite{BGLLPS} publishes the template drawings in Table~3 but neither the proportions nor the code for the lower bounds. We therefore state only two facts. (i) The printed lower bounds coincide with the maximum of the truncated formula over the drawn templates: our maximisation of the truncated formula over the proportions reproduces the printed values $0.0627947169$ and $0.0771621481$ to within $1.2\cdot10^{-10}$. (ii) The complete count is strictly larger. At the fitted proportions, the complete densities exceed the printed lower bounds by $4.04\cdot10^{-5}$ and $4.96\cdot10^{-5}$, respectively. For $F_{41}$ with all six parts of measure $\frac16$, the complete density is $224064/2901941$, which already exceeds the printed lower bound. (The fitted proportions are floating-point values; the comparisons were made at rational points within $10^{-12}$ of them.) For all three graphs, Lemma~\ref{lem:splice} gives still larger values (Section~\ref{sec:splice}).

\section{Improved lower bounds}\label{sec:lower}
Table~\ref{tab:main} lists all graphs for which we improve the lower bound of~\cite{BGLLPS}: $23$ of the $27$ graphs of their Table~3, and $F_{29}$ from their Table~2. Values are rounded \emph{down} to ten decimal places. The previous bounds are as printed in~\cite{BGLLPS}; their upper bounds are numerical SDP outputs and are not certified. Every new value is the exact density of a construction with rational parameters (for $F_{16}$, see Section~\ref{sec:splice}); the witnesses are included in the supplementary material. None of the new values exceeds the corresponding printed upper bound. We make no claim that any of the constructions is optimal.

{\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{llllll}
\caption{Improved lower bounds. ``lit.'': Lemma~\ref{lem:splice} or Lemma~\ref{lem:splice2} applied to published constructions; ``own comp.'': the same, with a component construction found by our search; ``classical'': plain or iterated blow-up of a classical vertex-transitive graph, balanced except for $F_{63}$ (Paley, Petersen, Kneser, rook, Clebsch, prism, cube; see Section~\ref{sec:classical}); ``new'': construction found by our search; $\dagger$: also affected by the counting gap of Section~\ref{sec:gap}; $^{*}$: graph from Table~2 of~\cite{BGLLPS}.}\label{tab:main}\\
\toprule
Graph & Edges & Prev.\ lower & New lower & Prev.\ upper & Source\\
\midrule
\endfirsthead
\toprule
Graph & Edges & Prev.\ lower & New lower & Prev.\ upper & Source\\
\midrule
\endhead
$F_{10}$ & \texttt{01,02,04,15} & 0.0856553997 & 0.0871277646 & 0.1026174578 & new \\
$F_{16}$ & \texttt{01,02,13,45} & 0.0639429360 & 0.0668066894 & 0.0685473237 & lit. \\
$F_{18}$ & \texttt{01,02,04,05,15} & 0.0937184727 & 0.0966073760 & 0.0966144422 & lit. \\
$F_{26}$ & \texttt{01,02,05,13,45} & 0.0293174175 & 0.0432004320 & 0.0432004682 & classical \\
$F_{29}$$^{*}$ & \texttt{03,04,13,15,45} & 0.0154340836 & 0.0155311392 & 0.0155317467 & lit.$^{\dagger}$ \\
$F_{30}$ & \texttt{02,04,13,15,45} & 0.0284858934 & 0.0432004320 & 0.0432388287 & classical \\
$F_{33}$ & \texttt{01,02,04,05,12,15} & 0.0688329004 & 0.0757017270 & 0.0759651323 & new \\
$F_{35}$ & \texttt{02,04,05,12,13,15} & 0.0625705719 & 0.0659179687 & 0.0668123578 & classical \\
$F_{39}$ & \texttt{01,03,04,05,13,45} & 0.0627947169 & 0.0628954271 & 0.0628954465 & lit.$^{\dagger}$ \\
$F_{40}$ & \texttt{01,02,04,05,13,45} & 0.0617310419 & 0.0633221777 & 0.0655364347 & new \\
$F_{41}$ & \texttt{01,02,05,14,15,45} & 0.0771621481 & 0.0772859008 & 0.0772859011 & lit.$^{\dagger}$ \\
$F_{42}$ & \texttt{01,02,03,14,15,45} & 0.0646104850 & 0.0657267544 & 0.0657267553 & new \\
$F_{44}$ & \texttt{01,03,04,13,15,45} & 0.0331231529 & 0.0398280180 & 0.0408582489 & lit. \\
$F_{45}$ & \texttt{01,02,04,13,15,45} & 0.0404606484 & 0.0411987697 & 0.0481709303 & classical \\
$F_{46}$ & \texttt{01,02,03,13,15,45} & 0.0405785145 & 0.0494385237 & 0.0602613357 & classical \\
$F_{47}$ & \texttt{02,03,04,13,15,45} & 0.0279081647 & 0.0432004320 & 0.0432004546 & classical \\
$F_{48}$ & \texttt{01,02,03,12,13,45} & 0.2004503964 & 0.2170138888 & 0.2178297373 & lit. \\
$F_{52}$ & \texttt{01,03,04,05,13,14,15,35,45} & 0.1917521577 & 0.2063756202 & 0.2067706555 & lit. \\
$F_{54}$ & \texttt{01,02,04,05,12,13,15} & 0.0452784522 & 0.0454557957 & 0.0469245022 & new \\
$F_{59}$ & \texttt{01,03,04,05,13,15,45} & 0.0544309552 & 0.0544416232 & 0.0582381881 & own comp. \\
$F_{61}$ & \texttt{01,02,03,04,13,15,45} & 0.0371530157 & 0.0455111710 & 0.0511213761 & classical \\
$F_{63}$ & \texttt{01,02,03,05,12,13,45} & 0.0688716894 & 0.0899107360 & 0.0905122900 & classical \\
$F_{66}$ & \texttt{01,02,04,05,12,14,15,45} & 0.1115873437 & 0.1120645562 & 0.1120734209 & lit. \\
$F_{74}$ & \texttt{01,03,04,12,13,35,45} & 0.0260416809 & 0.0487738788 & 0.0487738848 & classical \\
\bottomrule
\end{longtable}
}

\subsection{Splicing published constructions}\label{sec:splice}
Thirteen graphs of Table~3 of~\cite{BGLLPS} are disconnected. For eight of them, and for $F_{29}$, Lemma~\ref{lem:splice} or Lemma~\ref{lem:splice2} applied to constructions from the literature for the components gives a larger value; for $F_{59}$ we need a component construction of our own (Section~\ref{sec:f59}). In all cases except $F_{16}$ we take $W=xU\sqcup(1-x)U$, and $x$ is a rational number close to the optimum. The component constructions are taken from the literature on graphs with at most five vertices, namely the table of $5$-vertex graphs in~\cite{EZL15} and the exact results of~\cite{BHLP16,BP26,LMR23,PST19}, except for $F_{48}$, where we use the balanced complete $6$-partite graphon. We checked each of them against the cited source.
\begin{itemize}
\item $F_{29}=C_5\sqcup K_1$: $U$ is the iterated balanced blow-up of $C_5$ (optimal for $C_5$ by~\cite{BHLP16}). New value $0.0155311392$, larger than the maximum in Theorem~\ref{thm:conj}(3).
\item $F_{39}=H\sqcup K_1$, $H$ the bowtie: $\overline{H}=C_4\sqcup K_1$, whose inducibility $5/32$ was determined in~\cite[Theorem~3.14]{BP26}; $U$ is the complement of $K_{n,n}\sqcup K_{an,an}$. With $C$ as in Lemma~\ref{lem:splice}, this gives $\lambda_{F_{39}}\ge \frac{5}{32}\,C=(25\sqrt{10}-70)/144$.
\item $F_{41}=H\sqcup K_1$, where $\overline H$ is the tree $Y$ (the claw $K_{1,3}$ with one edge subdivided): $\lambda_Y=24/125$, attained by the balanced blow-up of $C_5$~\cite[Theorem~1.9]{PST19}. Here $U$ is the complement of that construction, and $\lambda_{F_{41}}\ge\frac{24}{125}\,C=(80\sqrt{10}-224)/375$.
\item $F_{52}=(K_5-e)\sqcup K_1$: $U$ is the balanced complete $8$-partite graphon, with $p(K_5-e,U)=525/1024$ (cf.~\cite[Theorem~1.13]{LMR23}).
\item $F_{18}$, $F_{44}$, $F_{66}$: $U$ is the construction for the $5$-vertex component (or its complement) listed in~\cite{EZL15}: the complement of $K_{n,n,n,n,n}\sqcup K_{an,\dots,an}$, the iterated blow-up of $K_3\otimes K_3\otimes K_2$, and the complement of $K_{n,n}\sqcup K_{2n,2n}\sqcup K_{2n,2n}$, respectively.
\item $F_{48}=(K_4-e)\sqcup K_2$: Lemma~\ref{lem:splice2} with $U_1=U_2$ the balanced complete $6$-partite graphon gives $125/576$.
\item $F_{16}=P_4\sqcup K_2$: Lemma~\ref{lem:splice2} with $U_2$ a clique gives $p(F_{16},W)=x^6p(F_{16},U_1)+15x^4(1-x)^2p(P_4,U_1)$. For $U_1$ we take the construction of~\cite[Proposition~1]{EZL15} for $P_4$: the graphon $A=K_4\otimes U'$, where $U'$ is the iterated balanced blow-up of the Paley graph $Q_9=K_3\square K_3$, a point of $A$ is a pair $(g,u)$ with $g$ uniform in $\{0,1,2,3\}$, and $(g,u)\sim(g',u')$ if and only if exactly one of $g\ne g'$ and $u\sim u'$ holds. It has $p(P_4,A)=1173/5824$. We computed $p(F_{16},A)=317309625/56398870528$ exactly. At a rational $x\approx0.66919$ the density is $0.0668066894$. The optimum over $x$ lies in $\mathbb{Q}(\sqrt{442148789247679})$. The graphon $A$ is not a step graphon. Finite step graphons with $325$ and $2917$ parts give $0.0667300536$ and $0.0668000620$, respectively; both exceed the previous lower bound $0.0639429360$.
\end{itemize}
Two disconnected graphs of Table~3, $F_{10}$ and $F_{33}$, are improved more by the single constructions of Section~\ref{sec:new} than by splicing. For $F_5$ and $F_{25}$, splicing gives less than the printed lower bound.

As a consistency check, we applied the same procedure to the $24$ disconnected graphs of Table~1 of~\cite{BGLLPS}, with rational proportions. No splice exceeds the proven value. For $10$ of these graphs ($F_0$, $F_1$, $F_3$, $F_7$, $F_8$, $F_{15}$, $F_{21}$, $F_{27}$, $F_{31}$, $F_{56}$), the rational splice is exactly equal to the proven value. For $9$ further graphs it is smaller than the proven value by at most $10^{-10}$, and for the remaining $5$ it is smaller by more than $10^{-10}$. In Table~2, splicing does not refute any further conjecture. The conjectured constructions for $F_9$ and $F_{76}$ are themselves splices of this form with irrational proportions; our rational splices for these two graphs are smaller than the conjectured values by less than $10^{-16}$.

\subsection{The path \texorpdfstring{$P_6=F_{30}$}{P6 = F30}}\label{sec:p6}
The previous lower bound for $F_{30}=P_6$ in~\cite{BGLLPS} is $0.0284858934$. The iterated balanced blow-up of $C_{t+1}$ gives $\lambda_{P_t}\ge t!/((t+1)^{t-1}-1)$. Even-Zohar and Linial~\cite[Section~4]{EZL15} attribute this bound to Exoo~\cite{Exoo86}, whose construction for $P_4$ from $C_5$ they describe in~\cite[Section~2]{EZL15}. For $t=6$ it gives $120/2801\approx0.0428418422$. The pentagonal prism $C_5\square K_2$, which is the circulant graph $\mathrm{Circ}(10;2,5)$, gives more. The plain balanced blow-up of the prism, which gives $27/625=0.0432$, appears in the thesis of Burgher~\cite[p.~21]{Bur25} as the limiting extremal structure for the triangle-free inducibility of $P_6$. The iterated balanced blow-up contains triangles and gives slightly more: the prism contains exactly $60$ induced copies of $P_6$, and $P_6$ is prime, so~\eqref{eq:prime} gives
\[
\lambda_{P_6}\ge\frac{720\cdot60}{10^6-10}=\frac{480}{11111}=0.0432004320\ldots .
\]
This exceeds $27/625$ by about $4.3\cdot10^{-7}$. The printed upper bound is $0.0432388287$. To our knowledge, the value $480/11111$ for $P_6$ has not appeared in the literature.

\subsection{Constructions found by search}\label{sec:new}
For $F_{10}$, $F_{33}$, $F_{40}$, $F_{42}$ and $F_{54}$, the best values we know come from templates found by a computer search over templates with at most $7$ parts. The search allowed $0/1$ patterns, recursive parts, and fractional densities, and took about $80$ minutes per graph. The optima were found in floating point; the witnesses are rational points (denominators at most $10^{12}$) at which we computed the density exactly.
\begin{itemize}
\item $F_{10}$: $6$ parts; a $0/1$ pattern on five parts, and one part joined to the others with density about $0.115$.
\item $F_{33}$: $6$ parts; one clique part and one fractional density of about $0.351$.
\item $F_{40}$: a recursive template with $7$ parts, three of them recursive and four of them cliques.
\item $F_{42}$: $7$ parts with a $0/1$ pattern and three clique parts. The proportions form three classes, $(a,a,a,b,b,b,c)$ with $3a+3b+c=1$, and the density on this family is $2160ab^2c(a^2+bc)$. Its maximum is the algebraic number $M$ of Conjecture~\ref{conj:f42}.
\item $F_{54}$: $7$ parts, with one clique part and several fractional densities.
\end{itemize}
Of these graphs, $F_{10}$ and $F_{33}$ are disconnected; the other three and their complements are connected, so Lemmas~\ref{lem:splice} and~\ref{lem:splice2} do not apply to them. We also tried substitution constructions, in which one part of a template for the quotient $F/S$ by a non-trivial module $S$ is replaced by a template for $F[S]$. For none of the $29$ graphs with a non-trivial module did this exceed the values in Table~\ref{tab:main}.

\subsection{Blow-ups of classical graphs}\label{sec:classical}
Exoo observed that the iterated blow-up of a graph other than $F$ can beat the iterated blow-up of $F$ itself (see~\cite[Section~2]{EZL15}). We evaluated the plain and iterated balanced blow-ups of a list of classical graphs and their complements against all graphs of Tables~2 and~3, and optimised the proportions of the best candidates. The list consisted of cycles, Paley graphs, rook graphs, Kneser graphs, complete graphs, tensor products in the sense of~\cite{EZL15}, all circulant graphs on $5$ to $13$ vertices, and several named vertex-transitive graphs. The constructions themselves are classical. To our knowledge, the resulting values for these particular graphs have not been given before, but we did not search the literature systematically. The following blow-ups improve Table~3 (besides $P_6$, Section~\ref{sec:p6}). All of them are balanced except the one for $F_{63}$.
\begin{itemize}
\item $F_{74}$: iterated blow-up of the Paley graph $Q_9=K_3\square K_3$ (the $3\times3$ rook graph). $Q_9$ contains exactly $36$ induced copies of $F_{74}$, and~\eqref{eq:prime} gives $360/7381$. The plain blow-up gives $320/6561$. The previous lower bound was $0.0260416809$.
\item $F_{26}$ and $F_{47}$: iterated blow-up of the Petersen graph, which contains $60$ induced copies of each. Both graphs are prime, and~\eqref{eq:prime} gives $480/11111$ for both.
\item $F_{63}$: plain blow-up of $K_5\square K_2=\mathrm{Circ}(10;2,4,5)$ (the complement of the crown graph), with optimised non-uniform proportions.
\item $F_{35}$: plain balanced blow-up of the cube $Q_3$, giving $135/2048$. Here $F_{35}$ has twins, so the formula for prime graphs does not apply; the value counts the copies in which two twins lie in the same part.
\item $F_{61}$: iterated blow-up of the Kneser graph $K(6,2)$, giving $17280/379687$.
\item $F_{45}$: iterated blow-up of the Clebsch graph, giving $576/13981$.
\item $F_{46}$: iterated blow-up of the rook graph $K_4\square K_4$, giving $3456/69905$.
\end{itemize}
For $F_{74}$, $F_{26}$ and $F_{47}$, these values are within $4\cdot10^{-8}$ of the printed upper bounds (Section~\ref{sec:exact}). For a vertex-transitive base graph, the balanced point is stationary for the proportions, but we have not shown that it is optimal within the corresponding template family. Only for $F_{63}$ did optimising the proportions increase the value.

\subsection{\texorpdfstring{$F_{59}$}{F59}}\label{sec:f59}
$F_{59}=H\sqcup K_1$, where $\overline H=P_4\sqcup K_1$. The construction for $\overline H$ listed in~\cite{EZL15} is the random graph $G(n,0.3)$, with $p(\overline H,G(n,0.3))=0.133413966$. Taking $U$ to be its complement and optimising $x$, Lemma~\ref{lem:splice} gives only $0.0543544418$, below the printed lower bound $0.0544309552$. Even if the edge probability is also re-optimised ($p\approx0.3045$), one gets only about $0.0543791$. Our search found a recursive template $U$ for $H$ with $p(H,U)=0.1335520097\ldots$ and $p(F_{59},U)=0.0020388837\ldots$. With this $U$, Lemma~\ref{lem:splice} gives the value $0.0544416232$ in Table~\ref{tab:main}. This is the only entry of the table that uses a component construction of our own. We also tried splices built from the $P_4$ construction of~\cite[Proposition~1]{EZL15}, of the form $xU\sqcup(1-x)U$ with $\overline U=yA\sqcup(1-y)B'$ for $B'$ empty, a clique, or $A$. The best value we found was about $0.0426777571$ (floating point), and an exact Bernstein-coefficient bound shows that these families stay below $0.0506$.

\section{Candidate exact values}\label{sec:exact}
For six graphs, the new lower bound is within $4\cdot10^{-8}$ of the upper bound printed in~\cite{BGLLPS}, which is a floating-point output of a flag-algebra SDP of order $N=8$. We conjecture that the inducibilities of these six graphs are attained by the constructions below; for $F_{39}$, $F_{41}$ and $F_{42}$ the conjectured values are the (algebraic) values of these constructions, which exceed the rational witnesses of Table~\ref{tab:main} by less than $2\cdot10^{-19}$. Table~\ref{tab:cand} summarises the evidence. We also ran our own flag-algebra SDP of order $N=7$ for these graphs (Clarabel, floating point; our implementation reproduces three proven values to within $6\cdot10^{-11}$). For all six graphs, our $N=7$ numerical upper bounds are still above the candidate values.

\begin{conjecture}\label{conj:f41}
$\lambda_{F_{41}}=(80\sqrt{10}-224)/375=0.0772859008359\ldots$, attained by $xU\sqcup(1-x)U$, where $U$ is the clique blow-up of the complement of $C_5$ and $x$ is optimal.
\end{conjecture}
\begin{conjecture}\label{conj:f42}
$\lambda_{F_{42}}=M=0.0657267544551624\ldots$, where $M$ is the real root of
\[
2812914500525136L^3-354375530135280L^2+16034597829900L-321696484375,
\]
attained by the $7$-part construction of Section~\ref{sec:new} (density $2160ab^2c(a^2+bc)$ with $3a+3b+c=1$).
\end{conjecture}
\begin{conjecture}\label{conj:f74}
$\lambda_{F_{74}}=360/7381$, attained by the iterated balanced blow-up of the Paley graph $Q_9$.
\end{conjecture}
\begin{conjecture}\label{conj:f39}
$\lambda_{F_{39}}=(25\sqrt{10}-70)/144=0.0628954271125\ldots$, attained by $xU\sqcup(1-x)U$, where $U$ is the complement of $K_{n,n}\sqcup K_{an,an}$ and $x$ is optimal.
\end{conjecture}
\begin{conjecture}\label{conj:petersen}
$\lambda_{F_{26}}=\lambda_{F_{47}}=480/11111$, attained in both cases by the iterated balanced blow-up of the Petersen graph.
\end{conjecture}

\begin{table}[ht]
\centering
\small
\caption{Evidence for the candidate values (all differences are floating-point). ``$N=8$ gap'': upper bound printed in~\cite{BGLLPS} minus the candidate value. ``$N=7$'': our numerical upper bound (``almost solved'' status of the solver for $F_{39}$, $F_{41}$, $F_{74}$). ``$N=7$ gap'': $N=7$ bound minus the candidate value.}\label{tab:cand}
\vspace{1ex}
\begin{tabular}{llllll}
\toprule
Graph & Candidate & Construction & $N=8$ gap & $N=7$ & $N=7$ gap\\
\midrule
$F_{41}$ & $(80\sqrt{10}-224)/375$ & splice & $2.6\cdot10^{-10}$ & $0.0772906109$ & $4.7\cdot10^{-6}$\\
$F_{42}$ & $M$ (cubic) & $7$-part search & $8.4\cdot10^{-10}$ & $0.0657267653$ & $1.1\cdot10^{-8}$\\
$F_{74}$ & $360/7381$ & iterated $Q_9$ & $5.9\cdot10^{-9}$ & $0.0487740048$ & $1.3\cdot10^{-7}$\\
$F_{39}$ & $(25\sqrt{10}-70)/144$ & splice & $1.9\cdot10^{-8}$ & $0.0629149560$ & $2.0\cdot10^{-5}$\\
$F_{47}$ & $480/11111$ & iterated Petersen & $2.3\cdot10^{-8}$ & $0.0432033524$ & $2.9\cdot10^{-6}$\\
$F_{26}$ & $480/11111$ & iterated Petersen & $3.6\cdot10^{-8}$ & $0.0442972760$ & $1.1\cdot10^{-3}$\\
\bottomrule
\end{tabular}
\end{table}

For $F_{39}$, $F_{41}$ and $F_{42}$, the candidate values are attained by constructions with irrational parameters; the rational witnesses in Table~\ref{tab:main} are smaller than the candidate values by less than $2\cdot10^{-19}$. The printed upper bounds have ten decimal places. Against the full-precision values in the computer notebook accompanying~\cite{BGLLPS}, the $N=8$ gaps for $F_{41}$, $F_{42}$ and $F_{74}$ are $2.9\cdot10^{-10}$, $8.2\cdot10^{-10}$ and $5.9\cdot10^{-9}$. Among the other graphs of Table~3 of~\cite{BGLLPS}, the closest are $F_{18}$ and $F_{66}$, with gaps of $7.1\cdot10^{-6}$ and $8.9\cdot10^{-6}$; we make no conjecture for them.

\section{Verification}\label{sec:verify}
All densities in this paper are exact (rational, or algebraic with an explicit minimal polynomial), except where marked as floating point. They were computed and checked as follows.

\emph{Independent exact implementations.} We used three exact implementations that share no code.
\begin{enumerate}
\item \emph{Vertex-map enumeration.} All maps from the vertices of $F$ to the parts of the template are enumerated with rational arithmetic, the factor of each map is computed directly, and the recursion is solved as a linear equation.
\item \emph{Set-partition enumeration with Lemma~\ref{lem:module}.} Only partitions of $V(F)$ into modules are enumerated, and the densities of the induced subgraphs inside recursive parts are computed by recursion over isomorphism classes. A second version of this engine handles systems of several step graphons that refer to each other, which is needed for the splices.
\item \emph{Profile algebra.} For the tensor-product graphon $K_4\otimes U'$ of $F_{16}$, densities are computed by conditioning on the $K_4$-labels. For the finite versions, the result was compared with direct counting in the explicit $36$- and $324$-vertex graphs.
\end{enumerate}
Each witness in Table~\ref{tab:main} was computed by at least two of these implementations, and the results agree exactly. In addition, the witnesses were recomputed by separately written review programs. As a floating-point check, the witnesses of our search (including those of Section~\ref{sec:new}) were also tested by direct Monte Carlo sampling from the graphons ($2\cdot10^6$ samples each; all $|z|$-scores at most $2.65$).

\emph{Regression tests.} Before every computation, the engines reproduce the proven values of~\cite{BGLLPS}: all proven constructions of Table~1 in the computer notebook accompanying~\cite{BGLLPS} (except $F_3$, which belongs to a different theory there), including the recursive constructions for $F_{43}$ and $F_{51}$ with value $24/1555$. No computed value exceeds a proven value. Our flag-algebra implementation reproduces the proven values of $F_4$ and $F_{12}$ (at $N=6$) and $F_2$ (at $N=7$) to within $6\cdot10^{-11}$.

\emph{Supplementary material.} The \texttt{anc/} directory in the Hexagon source archive for this version contains:
\begin{itemize}
\item \texttt{witnesses/}: one JSON file for each row of Table~\ref{tab:main} and for the three rows of Theorem~\ref{thm:conj} with a rational witness ($F_{22}$, $F_{34}$, $F_{62}$), giving the template (parts, measures, densities and recursive references) and the exact density;
\item \texttt{final\_table.csv}: our results for all $39$ graphs of Tables~2 and~3 of~\cite{BGLLPS};
\item \texttt{f29\_certificate.json}: the $36$-leaf subdivision tree and the Sturm data for step~(i) and step~(iv) of the proof for $F_{29}$;
\item \texttt{table1\_regression.json}: the $31$ proven constructions of Table~1 of~\cite{BGLLPS} with rational parameters, taken from the computer notebook accompanying~\cite{BGLLPS};
\item \texttt{verify.py}: a stand-alone verifier that uses only the Python standard library (\texttt{fractions}). It recomputes the exact density of every witness by enumerating all maps from $V(F)$ to the parts and solving the recursion as a linear system; for $F_{16}$ it recomputes $p(P_4,A)=1173/5824$ and $p(F_{16},A)$ by conditioning on the $K_4$-labels. It then checks that these exact densities agree with \texttt{final\_table.csv}, prints them rounded down to ten decimal places, and checks the $31$ regression cases, the values at the conjectured points of Theorem~\ref{thm:conj}, and the $F_{29}$ certificate (recomputing all $36$ leaf bounds and the Sturm sequence). It runs in a few seconds;
\item \texttt{README.log} and \texttt{verify\_output.log}: the file formats and the expected output.
\end{itemize}

\section*{Use of AI tools}
AI tools were used in the preparation of this manuscript, including for computations and for editing the text. All results were independently verified, and the author takes full responsibility for the content.

\section*{Acknowledgements}
We thank O.~Pikhurko for confirming, in an e-mail of 30 October 2026, the corrections concerning Conjectures~4.5, 4.8 and~4.10 (Theorem~\ref{thm:conj}(1),(2)), the counting gap for Conjecture~4.7 (Section~\ref{sec:gap}), and the drawing for $F_{62}$ (Remark~\ref{rem:f62}).


\begin{thebibliography}{99}
\raggedright

\bibitem{BHLP16} J.~Balogh, P.~Hu, B.~Lidick\'y, and F.~Pfender. Maximum density of induced $5$-cycle is achieved by an iterated blow-up of $5$-cycle. \emph{European J. Combin.}, 52: 47--58, 2016. \doi{10.1016/j.ejc.2015.08.006}.

\bibitem{BGLLPS} L.~Bodn\'ar, J.~Gao, J.~Le\'on, X.~Liu, O.~Pikhurko, and S.~Sun. The inducibility of $6$-vertex graphs. \arxiv{2606.00290v3}, 2026.

\bibitem{BGLLPSv4} L.~Bodn\'ar, J.~Gao, J.~Le\'on, X.~Liu, O.~Pikhurko, and S.~Sun. The inducibility of $6$-vertex graphs. \arxiv{2606.00290v4}, 2026.

\bibitem{Kyzlasov2026} O.~Kyzlasov. Preprint on six-vertex graph inducibility, version~3, 2026. \url{https://zenodo.org/records/24901058}.

\bibitem{BP26} L.~Bodn\'ar and O.~Pikhurko. Some exact inducibility-type results for graphs via flag algebras. \emph{Electron. J. Combin.}, 33(2): \#P2.39, 2026. \doi{10.37236/14612}.

\bibitem{Bur25} M.\,J. Burgher~Jr. \emph{On the triangle-free inducibility of paths, applications of flag algebra}. PhD thesis, University of Colorado Denver, 2025. \url{https://digital.auraria.edu/downloads/djhbw-vvf37/Burgher_ucdenver_0765N_11963.pdf}.

\bibitem{EZL15} C.~Even-Zohar and N.~Linial. A note on the inducibility of $4$-vertex graphs. \emph{Graphs Combin.}, 31(5): 1367--1380, 2015. \doi{10.1007/s00373-014-1475-4}.

\bibitem{Exoo86} G.~Exoo. Dense packings of induced subgraphs. \emph{Ars Combin.}, 22: 5--10, 1986.

\bibitem{LMR23} X.~Liu, D.~Mubayi, and C.~Reiher. The feasible region of induced graphs. \emph{J. Combin. Theory Ser. B}, 158: 105--135, 2023. \doi{10.1016/j.jctb.2022.09.003}.

\bibitem{PST19} O.~Pikhurko, J.~Slia\v{c}an, and K.~Tyros. Strong forms of stability from flag algebra calculations. \emph{J. Combin. Theory Ser. B}, 135: 129--178, 2019. \doi{10.1016/j.jctb.2018.08.001}.

\bibitem{PG75} N.~Pippenger and M.\,C. Golumbic. The inducibility of graphs. \emph{J. Combin. Theory Ser. B}, 19(3): 189--203, 1975. \doi{10.1016/0095-8956(75)90084-2}.

\bibitem{Raz07} A.\,A. Razborov. Flag algebras. \emph{J. Symbolic Logic}, 72(4): 1239--1282, 2007. \doi{10.2178/jsl/1203350785}.

\end{thebibliography}
\end{document}